\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\clos}{\operatorname{clos}}
\newcommand{\ThD}{\operatorname{ThD}}
\newcommand{\ExThD}{\operatorname{ExThD}}

\title{Learning from Replayed Labels with Random Points:\\ The Worst-Case Mistake Bound Is of Order $\sqrt{dT}$}
\hypersetup{pdftitle={Learning from Replayed Labels with Random Points: The Worst-Case Mistake Bound Is of Order sqrt(dT)},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In the replay setting of online learning, a learner outputs a hypothesis in each of $T$ rounds, and the label that it then sees is either the true label of the current point or the label that one of its own earlier hypotheses gives to this point. The learner is not told which. This is a basic model of a system that is trained on its own outputs. We study points that are drawn independently from a fixed distribution, and a nature that picks the source of each label after it has seen the point. For every intersection-closed class of VC dimension $d$ we show that the closure algorithm makes at most $e\sqrt{dT}+1$ mistakes in expectation, even if nature knows all points in advance. Conversely, for every $d$ there is an intersection-closed class of VC dimension $d$ on which every learner, proper or not, randomized or not, makes at least $\sqrt{dT}/1280$ mistakes in expectation for all $T\ge d$, for some distribution and target. The worst-case order over these classes is therefore $\sqrt{dT}$. For every single class with threshold dimension $\mathrm{ThD}\ge1$ we show the lower bound $\min\{\mathrm{ThD},\sqrt T\}/1280$; the previous best lower bound for intersection-closed classes was of order $\min\{\mathrm{ThD},\log T\}$. If nature has to choose the source of a label before the point is drawn, the closure algorithm makes at most $d(1+\ln(T/d))$ mistakes. So, for fixed $d$ and in the worst case over these classes, the order of these two steps separates $\log T$ from $\sqrt T$. The upper bound $e\sqrt{dT}+1$ is formalized in Lean.
\end{abstract}

\section{Introduction}

Systems that learn from data are increasingly trained on labels that earlier versions of the same system have produced. The replay setting of~\cite{src} is a clean model of this situation. In each round the learner commits to a hypothesis, a point arrives, and the learner sees a label. The label is either the truth or the output of one of the learner's own earlier hypotheses on this point, and the learner does not know which of the two it sees. Only errors on true labels count as mistakes.

For points that are chosen adaptively, the optimal number of mistakes for large $T$ is known up to constants: it is the extended threshold dimension $\ExThD(\HH)$ of the class~\cite{src}. For points that are drawn independently from a fixed distribution, the previous best bounds for intersection-closed classes are $O(\min\{\ThD(\HH),\,d\log T\})$ from above, where $d$ is the VC dimension and $\ThD$ the threshold dimension, and $\Omega(\min\{\ThD(\HH),\log T\})$ from below for deterministic learners~\cite{src}. The same model has been studied for language generation in~\cite{gen}.

With random points, one detail of the model matters. Nature sees the point $x_t$ and then shows a label. If nature may use $x_t$ when it decides between the truth and a replay, it can show the truth only on points where the truth teaches the learner little, and hide the truth on the other points. We determine the worst-case number of mistakes in this model.

\paragraph{Results.} Let $\HH$ be a class of subsets of a domain, $d\ge1$ its VC dimension, and $T\ge d$.
\begin{itemize}
\item \emph{Upper bound} (Theorem~\ref{thm:upper}). If $\HH$ is intersection-closed, the closure algorithm makes at most $\min\{\ThD(\HH),\,e\sqrt{dT}+1\}$ mistakes in expectation, even if nature knows all points in advance. The term $\ThD(\HH)$ is from~\cite{src}.
\item \emph{Lower bound in the worst case} (Theorem~\ref{thm:lower}). For every $d$ there is one intersection-closed class of VC dimension $d$ such that, for every $T\ge d$, every learner makes at least $\sqrt{dT}/1280$ mistakes in expectation, for some distribution and some target.
\item \emph{Lower bound for every class} (Theorem~\ref{thm:each}). If $\ThD(\HH)\ge1$, every learner makes at least $\min\{\ThD(\HH),\sqrt T\}/1280$ mistakes in expectation, for some distribution and some target in $\HH$.
\item \emph{Order of the steps} (Proposition~\ref{prop:var}). If nature always shows the truth, or if it chooses the source of each label before the point is drawn, the closure algorithm makes at most $d(1+\ln(T/d))$ mistakes in expectation.
\end{itemize}
Theorems~\ref{thm:upper} and~\ref{thm:lower} together give the order $\sqrt{dT}$ for the worst case over intersection-closed classes of VC dimension $d$.

\begin{table}[t]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & Previous best bound~\cite{src} & This paper\\
\midrule
Upper bound, intersection-closed & $O(\min\{\ThD,\,d\log T\})$ & $\min\{\ThD,\,e\sqrt{dT}+1\}$\\
Lower bound, worst case for given $d$ & $\Omega(\log T)$ (implied by~\cite{src}) & $\sqrt{dT}/1280$\\
Lower bound, every class & $\Omega(\min\{\ExThD,\log T\})$ & $\min\{\ThD,\sqrt T\}/1280$\\
\bottomrule
\end{tabular}
\caption{Expected number of mistakes with independent points, if nature picks the source of a label after seeing the point. The previous lower bounds for general classes are for deterministic learners, the new ones for all learners. In the last row $\ThD$ can be smaller than $\ExThD$ if the class is not intersection-closed. The bounds $d\log T$ and $\sqrt{dT}$ in the first row refer to different readings of the model, see below.}
\label{tab:cmp}
\end{table}

\paragraph{Relation to the bound $d\log T$.}
The comparison refers to arXiv version~1 of~\cite{src}. The definitions there do not spell out whether nature may use $x_t$ when it picks the source of the label; the proof of the lower bound there for independent points uses it. The analysis of the term $d\log T$ considers the nature that always shows the truth. In the model in which nature sees the point first, Theorem~\ref{thm:lower} shows that an upper bound of this order is not possible in general. This hints at a possible gap between the stated model and the assumption behind this term. The bound of order $\min\{N,\log T\}$ for thresholds on $N$ points in~\cite{src} is derived in the same way, and the same remark applies to it. In~\cite{src} nature may also pick the target at the end, consistent with the labels. Theorem~\ref{thm:upper} covers this, and our lower bounds hold already for a target that is fixed before the game. Proposition~\ref{prop:var} shows that, for a fixed target, the bound of order $d\log T$ holds in two natural variants of the model. The term $\ThD(\HH)$ and the results of~\cite{src} on adaptively chosen points are not affected.

\paragraph{Ideas.} For the upper bound we use that the mistakes of the closure algorithm form a \emph{free} subsequence of the points: no point lies in the closure of the earlier ones. The longest free subsequence depends only on the points, not on the labels. For initial segments of a line, a free sequence is an increasing sequence, and the longest increasing subsequence of $T$ random points has length about $2\sqrt T$~\cite{ls,vk}. We show that the VC dimension controls the general case: among the $k!$ orders of $k$ points at most $d^k$ are free. For the lower bound, nature walks along a chain of points and reveals the truth at one point after the other. Each step either costs the learner a mistake or gives nature both labels of a point for which the truth is still undecided. Such a point is called a trap in~\cite{src}, and there nature can cause a mistake in every second visit on average.

\section{Model}\label{sec:model}

Let $X$ be a domain and $\HH$ a non-empty class of subsets of $X$. We identify a set with its indicator function, so $h(x)=1$ means $x\in h$. Let $D$ be a distribution on $X$ and $f^*\in\HH$ the target. In round $t=1,\dots,T$:
\begin{enumerate}
\item the learner outputs a hypothesis $h_t\subseteq X$, which may depend on the points and labels of the earlier rounds and on random coins;
\item a point $x_t$ is drawn from $D$, independently of the past;
\item nature shows a label $y_t\in\{f^*(x_t)\}\cup\{h_i(x_t):i<t\}$. Its choice may depend on $x_t$ and on the whole history.
\end{enumerate}
Round $t$ is a \emph{mistake} if $y_t=f^*(x_t)$ and $y_t\ne h_t(x_t)$. The learner is not told which labels are true. Let $M_T$ be the number of mistakes.

The threshold dimension $\ThD(\HH)$ is the largest $k$, or $\infty$ if there is no largest one, such that there are points $z_1,\dots,z_k\in X$ and sets $g_0,\dots,g_k\in\HH$ with $g_i(z_j)=1$ if and only if $j\le i$.

The class $\HH$ is \emph{intersection-closed} if every intersection of a non-empty subfamily of $\HH$ is in $\HH$. For a set $S$ that is contained in some member of $\HH$, let $\clos(S)$ be the smallest member of $\HH$ that contains $S$. The \emph{closure algorithm}~\cite{hsw,src} starts with $h_1=\clos(\emptyset)$. If it sees $y_t=1$ on a point with $h_t(x_t)=0$, it sets $h_{t+1}=\clos(h_t\cup\{x_t\})$, and otherwise $h_{t+1}=h_t$.

A sequence $z_1,\dots,z_k$ is \emph{free} if all its points lie in one member of $\HH$ and $z_j\notin\clos(\{z_1,\dots,z_{j-1}\})$ for every $j$. For uncountable $X$ we assume, as is usual, that the set of free sequences of length $k$ is measurable for every $k$. This is automatic for countable $X$. Without such an assumption the upper bound can fail: under the continuum hypothesis, take the initial segments of a well-order of $[0,1]$ of type $\omega_1$ and the uniform distribution. Every proper initial segment is countable there, so for the target $[0,1]$ and true labels every round is a mistake with probability 1.

\section{Upper bound}

\begin{theorem}\label{thm:upper}
Let $\HH$ be intersection-closed with VC dimension $d\ge1$. For every distribution $D$ and every $T\ge1$, the closure algorithm satisfies
\[
\E[M_T]\ \le\ \min\{\ThD(\HH),\ e\sqrt{dT}+1\} .
\]
This holds also if the target and all labels may depend on the whole sequence $x_1,\dots,x_T$.
\end{theorem}

The proof uses three lemmas. Let $L$ be the length of the longest free subsequence of $x_1,\dots,x_T$.

\begin{lemma}\label{lem:free}
For all legal labels $M_T\le L\le\ThD(\HH)$.
\end{lemma}
\begin{proof}
By induction $h_t\subseteq f^*$ and $h_1\subseteq h_2\subseteq\cdots$. Indeed, suppose the algorithm sees $y_t=1$ on a point with $h_t(x_t)=0$. Then $h_i(x_t)=0$ for all $i<t$, so the label is not a replay. It is the truth, and $f^*$ contains $h_t\cup\{x_t\}$ and hence its closure. So every update is a mistake. Conversely, let round $t$ be a mistake. Since $h_t\subseteq f^*$, we have $f^*(x_t)=1$ and $h_t(x_t)=0$, and the algorithm makes an update. So the mistakes are exactly the updates. If $z_1,\dots,z_k$ are the points of the updates, the hypothesis before the $j$th update is $\clos(\{z_1,\dots,z_{j-1}\})$, and $z_j$ is not in it. All $z_j$ lie in $f^*$. So they form a free subsequence, and $M_T\le L$.

Let $z_1,\dots,z_k$ be free and $g_i=\clos(\{z_1,\dots,z_i\})$ for $0\le i\le k$. If $j\le i$ then $z_j\in g_i$. If $j>i$ then $z_j\notin g_{j-1}\supseteq g_i$. So $\ThD(\HH)\ge k$.
\end{proof}

\begin{lemma}\label{lem:extreme}
Let $S$ be a finite multiset of points in one member of $\HH$. Call $z\in S$ extreme if $z\notin\clos(S\setminus\{z\})$, where one copy of $z$ is removed. Then $S$ has at most $d$ extreme points.
\end{lemma}
\begin{proof}
A repeated point is not extreme. We show that the set $E$ of extreme points is shattered. Let $B\subseteq E$ and $g=\clos(S\setminus(E\setminus B))\in\HH$. Then $B\subseteq g$. For $z\in E\setminus B$ we have $g\subseteq\clos(S\setminus\{z\})$, and so $z\notin g$. Hence $g\cap E=B$.
\end{proof}

\begin{lemma}\label{lem:prob}
For $k$ independent points from $D$, the probability that they form a free sequence is at most $d^k/k!$.
\end{lemma}
\begin{proof}
For a multiset $S$ of $k$ points let $N(S)$ be the number of its $k!$ orders (with copies distinguished) that are free. If $S$ is not contained in a member of $\HH$, then $N(S)=0$. Otherwise, in a free order the last point is extreme in $S$, and the order of the other points is free. By Lemma~\ref{lem:extreme}, $N(S)$ is a sum of at most $d$ terms $N(S\setminus\{z\})$, and by induction $N(S)\le d^k$. All $k!$ orders of independent points have the same probability to be free, so this probability is at most $d^k/k!$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
By Lemma~\ref{lem:free} it remains to bound $\E[L]$. Put $a=e\sqrt{dT}$. A union bound over the $\binom Tk$ subsequences of length $k$, Lemma~\ref{lem:prob}, and $k!\ge(k/e)^k$ give
\[
\Pr[L\ge k]\ \le\ \binom Tk\frac{d^k}{k!}\ \le\ \frac{T^kd^k}{(k!)^2}\ \le\ \Big(\frac ak\Big)^{2k} .
\]
For $k\ge a$ we use $a/k\le e^{a/k-1}$ and obtain $\Pr[L\ge k]\le e^{-2(k-a)}$. Let $m=\lceil a\rceil=a+s$ with $0\le s<1$. Then
\[
\E[L]=\sum_{k\ge1}\Pr[L\ge k]\ \le\ (m-1)+\sum_{k\ge m}e^{-2(k-a)}\ =\ a+s-1+\frac{e^{-2s}}{1-e^{-2}} .
\]
The right-hand side is convex in $s$, and for $s=0$ and $s=1$ it equals $a+1/(e^2-1)<a+1$.
\end{proof}

\begin{remark}
The proof gives $e\sqrt{dT}+1/(e^2-1)$, and $1/(e^2-1)<0.157$. In this generality the constant $e$ cannot be replaced by a constant below $2$. Let $X$ be the disjoint union of $d$ copies of $[0,1]$ with the uniform distribution, and let $\HH$ consist of all unions of initial segments (empty, closed, or half-open), one for each copy. This class is intersection-closed and has VC dimension $d$. Take the target $X$. A nature that knows all points shows the truth in round 1 and on a longest free subsequence among the later points in the other copies; on every other point on which the current hypothesis is 0 it replays the 0 of $h_1=\emptyset$, and elsewhere it shows the truth. Each of the chosen points is a mistake. In each copy a free subsequence is an increasing one, and by~\cite{ls,vk} the longest one among $N$ random points has length $(2-o(1))\sqrt N$ in expectation. The number of points in a copy is binomial with mean $T/d$ and concentrates around it as $T/d\to\infty$, and the copy of the first point, which is left out, costs a factor $1-1/d$. So there are $(2-o(1))\sqrt{dT}$ mistakes in expectation as $d\to\infty$ and $T/d\to\infty$.
\end{remark}

\begin{proposition}\label{prop:var}
Let $\HH$ be intersection-closed with VC dimension $d\ge1$, and let $T\ge d$. Suppose that the target is fixed in advance and that, in every round, nature decides before $x_t$ is drawn whether it shows the truth or the label of $h_i$ for a given $i<t$; this choice may depend on the history. Then the closure algorithm makes at most $d(1+\ln(T/d))$ mistakes in expectation. In particular this holds if nature always shows the truth.
\end{proposition}
\begin{proof}
A replay round causes no update and no mistake, by the proof of Lemma~\ref{lem:free}. Since the source is chosen before the point is drawn, the points of the truth rounds are independent draws from $D$. If there are fewer than $T$ of them, we continue the sequence with further independent draws; this can only add mistakes. So let $z_1,\dots,z_T$ be independent draws, and let $Z_s$ be the multiset of those among $z_1,\dots,z_s$ that lie in $f^*$. Before the $s$th truth round the hypothesis is $\clos(Z_{s-1})$. It is also the closure of the free subsequence of $Z_{s-1}$ that the updates select, so the events below are measurable under the assumption of Section~\ref{sec:model} if $f^*$ is measurable. So the $s$th truth round is a mistake only if $z_s$ lies in $f^*$ and is an extreme point of $Z_s$. By Lemma~\ref{lem:extreme} the multiset $Z_s$ has at most $d$ extreme points, and by symmetry the last of $s$ points is one of them with probability at most $\min\{1,d/s\}$. The sum over $s\le T$ is at most $d+\sum_{s=d+1}^Td/s\le d+d\ln(T/d)$.
\end{proof}

\section{Lower bounds}

\begin{theorem}\label{thm:lower}
For every $d\ge1$ there is an intersection-closed class of VC dimension $d$ with the following property. For every $T\ge d$ and every learner, possibly randomized and improper, there are a distribution, a target in the class and a nature with $\E[M_T]\ge\sqrt{dT}/1280$.
\end{theorem}

\begin{theorem}\label{thm:each}
Let $\HH$ be any class with $\ThD(\HH)\ge1$, and let $T\ge1$. For every learner, possibly randomized and improper, there are a distribution, a target in $\HH$ and a nature with $\E[M_T]\ge\min\{\ThD(\HH),\sqrt T\}/1280$.
\end{theorem}

The distribution and the target are fixed before the game. They may depend on the learner's strategy and on $T$, but not on its coins. Both theorems follow from one construction.

\subsection{The chain game}

Take $d$ disjoint chains, each with $n\ge4$ points that we denote by $1,\dots,n$. Assume that the class, restricted to these $dn$ points, contains every union of initial segments $\{1,\dots,k\}$ with $1\le k\le n-1$, one for each chain.

\begin{lemma}\label{lem:chain}
If $T\ge dn^2$, then for every learner there are a distribution on the $dn$ points, a target and a nature with $\E[M_T]\ge dn/1024$.
\end{lemma}

\paragraph{Distribution.} Pick a chain uniformly. In the chain, pick each of the \emph{anchors} $1$ and $n$ with probability $1/4$, and each of the $n-2$ \emph{inner} points $2,\dots,n-1$ with probability $1/(2(n-2))$. So each inner point has probability $q=1/(2d(n-2))$.

\paragraph{Targets.} We draw the target at random, independently for each chain. A fair coin picks the direction, up or down. The direction down is the direction up after the chain is reversed and the two labels are swapped. This maps the segment $\{1,\dots,k\}$ to $\{1,\dots,n-k\}$, so it maps the allowed targets to allowed targets. We describe the direction up. With probability $1/2$ the target is $\{1,\dots,n-1\}$, which we call the \emph{top} target. Otherwise an inner point $p$ is drawn uniformly, and the target is $\{1,\dots,p\}$ or $\{1,\dots,p-1\}$ with probability $1/2$ each. Point $1$ always has the true label $1$, and point $n$ always has the true label $0$, in both directions.

\paragraph{Nature.} In round 1 nature shows the truth. From round 2 on it plays as follows in each chain. Let $Z$ be the set of inner points on which $h_1$ is $0$. Anchors get the truth, and inner points outside $Z$ get the label $h_1=1$. A pointer starts at the smallest point of $Z$. Points of $Z$ below the pointer get the truth, and points of $Z$ above it get the label $h_1=0$. If the pointer itself is drawn:
\begin{itemize}
\item[(a)] If the pointer is not $p$, or if it is $p$ and the learner's current hypothesis is $0$ on it, nature shows the truth. If the truth is $1$, the pointer moves to the next point of $Z$.
\item[(b)] If the pointer is $p$ and the current hypothesis is $1$ on $p$, nature shows $h_1(p)=0$. The pointer stays at $p$ for the rest of the game, and from the next round on nature shows on $p$ the label that the current hypothesis does not give to $p$.
\end{itemize}
For the top target there is no $p$, and only (a) applies. All labels are legal: in case (b) the hypothesis $h_1$ gives the label $0$ to $p$ and the hypothesis of this round gives the label $1$, so later both labels are available as replays. When the pointer has passed the last point of $Z$, all points of $Z$ get the truth.

\begin{proof}[Proof of Lemma~\ref{lem:chain}]
Fix a chain, the targets of the other chains, and the coins of the learner. Then $h_1$ is fixed. The set $Z$ for the direction up consists of the inner points with $h_1=0$, and for the direction down of those with $h_1=1$. So with probability at least $1/2$ the direction is such that $|Z|\ge(n-2)/2$. With probability $1/2$, independently, the first point of the game is an anchor of some chain. We assume both events. By symmetry we can take the direction up. The label in round 1 is then the same for all targets.

\emph{The game with the top target up to round $R=\lceil T/2\rceil$.} All inner points have the true label $1$, so the pointer moves each time it is drawn, and each point is the pointer at most once. In each round from 2 on, the pointer is drawn with probability $q$, independently of the past, until $Z$ is used up. So the number of these draws is distributed like $\min\{B,|Z|\}$, where $B$ is binomial with $R-1$ trials and success probability $q$. From $R-1\ge T/2-1\ge dn^2/2-1$ we get
\[
\E[B]\ \ge\ \frac{dn^2-2}{4d(n-2)}\ \ge\ \frac n4 ,
\]
since $dn^2-2\ge dn(n-2)$. A median of a binomial variable is at least its mean rounded down, so $B\ge\lfloor n/4\rfloor$ with probability at least $1/2$. Moreover $|Z|\ge(n-2)/2\ge n/4$. So the expected number of draws of the pointer is at least $\lfloor n/4\rfloor/2\ge n/16$. Let $N_0$ and $N_1$ count the draws of the pointer in rounds $2,\dots,R$ in which the current hypothesis gives the label $0$ and $1$ to it. Then $\E[N_0+N_1]\ge n/16$.

\emph{Mistakes with the top target.} Each draw counted in $N_0$ is a mistake, since nature shows the truth $1$. So the expected number of mistakes in the chain is at least $\E[N_0]$.

\emph{Mistakes with the other targets.} For an inner point $p$ let $s_p$ be the probability, in the game with the top target, that $p$ is drawn as the pointer in one of the rounds $2,\dots,R$ while the current hypothesis gives it the label $1$. Each point is the pointer at most once, so $\sum_ps_p=\E[N_1]$. Consider the targets $\{1,\dots,p\}$ and $\{1,\dots,p-1\}$. Until $p$ is drawn as the pointer, nature shows the same labels as for the top target, since the pointer is at most $p$ and all inner points below $p$ have the true label $1$. If $p$ is then drawn while the current hypothesis gives it the label $1$, case (b) applies. From then on nature shows the same labels for both targets: on $p$ the rule does not use the target, and the points below $p$ have the true label $1$ for both. So the learner behaves in the same way for both targets, and each later draw of $p$ is a mistake for exactly one of them. After round $R$ there are $\lfloor T/2\rfloor\ge(dn^2-1)/2$ rounds, and $p$ is drawn in each of them with probability $q$, independently of the past. The expected number of these draws is at least
\[
\frac{dn^2-1}{4d(n-2)}\ \ge\ \frac n4 .
\]
So the expected numbers of mistakes for the two targets add up to at least $s_pn/4$. The average over the two targets and over the $n-2$ choices of $p$ is at least
\[
\frac1{2(n-2)}\sum_p\frac{s_pn}4\ \ge\ \frac{\E[N_1]}8 .
\]

\emph{Conclusion.} The two events that we assumed have probability at least $1/4$ together, and the top target and the other targets have probability $1/2$ each. So the expected number of mistakes in the chain is at least
\[
\frac14\cdot\frac12\Big(\E[N_0]+\frac{\E[N_1]}8\Big)\ \ge\ \frac1{64}\cdot\frac n{16}\ =\ \frac n{1024} .
\]
Summing over the $d$ chains gives $dn/1024$ for the random target, and so at least this much for some fixed choice of the directions, the targets and the points $p$.
\end{proof}

\subsection{Proofs of the two theorems}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $X$ be the disjoint union of $d$ copies of the positive integers, and let $\HH$ consist of all unions of initial segments, one for each copy, where the empty segment and the whole copy are allowed. This class is closed under arbitrary intersections. It shatters a set with one point in each copy, and it does not shatter two points of the same copy. So its VC dimension is $d$.

Let $T\ge16d$. We apply Lemma~\ref{lem:chain} to the first $n=\lfloor\sqrt{T/d}\rfloor\ge4$ points of each copy. Here $T\ge dn^2$, and $n\ge\frac45\sqrt{T/d}$. So the expected number of mistakes is at least $dn/1024\ge\sqrt{dT}/1280$.

Let $d\le T<16d$. Let $D$ be uniform on the first points of the $d$ copies. The target gives each of them a label by a fair coin, and nature always shows the truth. The first visit of each point is a mistake with probability $1/2$. The expected number of visited points is $d(1-(1-1/d)^T)\ge(1-1/e)d$. With $d>\sqrt{dT}/4$ the expected number of mistakes is at least $(1-1/e)\sqrt{dT}/8>\sqrt{dT}/1280$ for the random target, and so for some fixed target.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:each}]
Let $n$ be the largest integer with $n\le\min\{\ThD(\HH),\sqrt T\}$, and write $m=\min\{\ThD(\HH),\sqrt T\}$. By the definition of $\ThD$ there are $n$ points on which $\HH$ contains all initial segments. If $n\ge4$, Lemma~\ref{lem:chain} with $d=1$ gives at least $n/1024\ge m/1280$ mistakes. If $n<4$, then $m<4$. Let $D$ be concentrated on one point on which $\HH$ has both labels, draw one of the two targets by a fair coin, and let nature show the truth. Round 1 is a mistake with probability $1/2\ge m/8$.
\end{proof}

\section{Formal verification}

The bound $\E[M_T]\le e\sqrt{dT}+1$ of Theorem~\ref{thm:upper} is formalized in Lean~4 with Mathlib (Lean \texttt{v4.36.0-rc1}, Mathlib revision \texttt{d875a8d}). The formal statement covers independent points with a common law on a measurable space, a target and labels that may depend on all points, and the measurability assumption of Section~\ref{sec:model} as a hypothesis, which is proved for countable domains. It uses no other unproved premise and only the standard axioms of Lean. The bound $\ThD(\HH)$, Proposition~\ref{prop:var}, and Theorems~\ref{thm:lower} and~\ref{thm:each} are proved in this paper and are not formalized. The files are in the folder \texttt{laif/replay-stochastic} of \url{https://github.com/ssenge/LAIF}. The folder also contains scripts that check the count in the proof of Lemma~\ref{lem:prob} exactly on small classes and that run the nature of the chain game against several learners, with a test that each label is legal.

\section{Discussion}

\paragraph{Single classes.} The order $\sqrt{dT}$ is the worst case over intersection-closed classes of VC dimension $d$. For a single class the bounds are $\min\{\ThD(\HH),e\sqrt{dT}+1\}$ from above and $\min\{\ThD(\HH),\sqrt T\}/1280$ from below. They can differ by a factor of order $\sqrt d$.

\paragraph{Classes that are not intersection-closed.} For these, only Theorem~\ref{thm:each} applies. When $T$ is large, the lower bound of~\cite{src} in terms of $\ExThD(\HH)$ can be larger.

\paragraph{Constants.} We did not optimize the constant $1/1280$.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models from Anthropic searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{src} D.~Dmitriev, H.~Eskelund Franck, C.~Heinzler, A.~Sanyal. Learning in an echo chamber: online learning with replay adversary. ACM-SIAM Symposium on Discrete Algorithms (SODA), 2026. arXiv:2509.25135v1 (2025).
\bibitem{gen} G.~Racca, M.~Valko, A.~Sanyal. Language generation with replay: a learning-theoretic view of model collapse. International Conference on Machine Learning (ICML), 2026. arXiv:2603.11784.
\bibitem{hsw} D.~Helmbold, R.~Sloan, M.~K.~Warmuth. Learning nested differences of intersection-closed concept classes. Machine Learning 5, 165--196, 1990.
\bibitem{ls} B.~F.~Logan, L.~A.~Shepp. A variational problem for random Young tableaux. Advances in Mathematics 26, 206--222, 1977.
\bibitem{vk} A.~M.~Vershik, S.~V.~Kerov. Asymptotics of the Plancherel measure of the symmetric group and the limiting form of Young tableaux. Soviet Mathematics Doklady 18, 527--531, 1977.
\end{thebibliography}
\end{document}